\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfauthor={Wren Aquila},pdftitle={An explicit threshold for two primes and four powers of two under GRH}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\M}{\mathfrak M}
\newcommand{\mi}{\mathfrak m}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sigo}{\sigma_{\rm odd}}
\newcommand{\Ctw}{C_2}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ord}{ord}
\title{An explicit threshold for two primes and four powers of two under GRH}
\author{Wren Aquila}
\date{3 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give an explicit form of Droll's four-power theorem, using his signed design, polytope and facet certificates, polynomial majorant, periodic singular-series certificate and order sums, cyclic windows, Fej\'er rows and Schur bound, Heath-Brown decomposition, and class-restricted sieve weights. Karalis and Cleveland supply the explicit zero formula and Poisson-kernel identity. We assemble the sharp major arcs with the weights modulo three, make the step variance and class sieve explicit, give a uniform numerical bound for the transfer-operator prefactor by bounded distortion, and give two divisor estimates, one for lifted frequencies and one for truncated factorization counts. Under Dirichlet GRH and the stated preprint inputs, every even \(N\ge 2\exp(40\,000\,000)\) is a sum of two primes and exactly four positive powers of two. For \(L=\lfloor\log_2N-\sqrt{\log_2N}\rfloor\), the weighted count divided by \(2NL^4\) exceeds \(0.0038\), and exceeds \(0.0060\) if \(3\nmid N\). The threshold has about 17.4 million decimal digits. The range below it is untreated.
\end{abstract}

\section{Statement and notation}
Droll's preprint gives a positive lower bound for his signed count above an existential threshold. His proof is effective in principle under Dirichlet GRH, and he writes that numerical thresholds were not tracked. \cite[\S1, opening paragraph of \S2, and Theorems 1.1 and 2.1]{D}
To make his theorem explicit we keep the signed parity design, the polytope and facet certificates, the polynomial majorant, the periodic singular-series certificate and the order sums.
His clipped progressions, cyclic windows, Heath-Brown decomposition with its finite Fourier cutoff, Fej\'er rows and Schur estimate transfer the exceptional-set bound to the primes. His weights modulo three, class-sieve weights and parity pair counts control the remaining pair energy. We use the zero formula and kernel identity of Karalis and Cleveland to put the modulus-three calculation on sharp arcs and to obtain an explicit variance constant and class sieve. Bounded distortion gives a uniform numerical upper bound for the finite-length constant stated existentially in Droll's Proposition~4.3(i). A divisor average over lifted frequencies and a truncation of the factorization coefficients then give a numerical onset for the row estimate. \cite[Theorems 1.1, 2.1 and \S7.3]{D}\cite[Lemmas 5.3 and 5.10]{KC}

For the statement we take the counting function and its normalization from Aquila. The separate proof in that paper remains nonexplicit. The larger lower bound below occurs when \(3\nmid N\), as dictated by Droll's class margins. \cite[\S1]{Aq}\cite[Lemma 7.3, proof]{D}

\begin{theorem}\label{th:main}
Assume Dirichlet GRH, namely that every zero in \(0<\Re s<1\) of every Dirichlet \(L\)-function, including \(\zeta\), has real part \(1/2\).
Take as inputs Droll's four certificate statements in \S\ref{sec:inputs} (facets, polynomial majorant, periodic singular series and order sums), and the Karalis--Cleveland explicit formulas and bounds specified there. Let \(N\ge 2\exp(40\,000\,000)\) be an even integer. Write
\begin{equation}\label{eq:count}
 L=\left\lfloor\log_2 N-\sqrt{\log_2 N}\right\rfloor,\qquad
 r_4(N)=\!\!\!\sum_{\substack{N=p_1+p_2+\sum_{i=1}^4 2^{\nu_i}\\
 N^{3/4}<p_1,p_2\le N,\quad 1\le\nu_i\le L}}\!\!(\log p_1)(\log p_2).
\end{equation}
The primes are ordered, the four exponents are ordered, and repetitions are allowed. Then
\[
 \frac{r_4(N)}{2NL^4}>0.0038,\qquad
 \frac{r_4(N)}{2NL^4}>0.0060\quad\text{if }3\nmid N.
\]
In particular every such \(N\) has a representation with four positive powers of two.
\end{theorem}

Under GRH, Pintz and Ruzsa prove their result for each fixed \(K\ge7\) above a constant \(N_0(K)\) which they describe as explicit. They give no numerical value. \cite[Theorem 1]{PR}
Heath-Brown and Puchta obtained seven powers under GRH independently of Pintz and Ruzsa. \cite[Theorem 2]{HBP}
Under GRH, Johnston and Trudgian obtain six powers and Li and Liu at most five for all sufficiently large even integers. \cite[Theorem 1]{JT}\cite[Theorem 1.2]{LL}
Signed combinations of representation counts were used in this problem by Li and Liu \cite[\S2]{LL}.
Karalis and Cleveland reach every even integer from \(4\) onwards under GRH with at most six powers. \cite[Theorem 1]{KC}
We know of no earlier numerical threshold for four powers. Theorem~\ref{th:main} says nothing about even \(N<2\exp(40\,000\,000)\).
Alp\"oge has announced a proof of Dirichlet GRH. \cite{Al}

Throughout the proof assume the hypotheses of Theorem~\ref{th:main} and fix an even integer \(N\ge 2\exp(40\,000\,000)\).
All logs without subscripts are natural. The circle \(\T=\mathbb R/\mathbb Z\) has probability measure, \(e(x)=\exp(2\pi ix)\), and \(\|\alpha\|\) is distance to the nearest integer. Use the fixed parameters
\begin{equation}\label{eq:scales}
 \begin{gathered}
 X=N/2,\qquad w=\log X,\qquad t=\log N,\qquad V=1+t,\\
 \ell=2\lfloor L/2\rfloor,\qquad P=\sqrt N/t^{80},\qquad Q=\sqrt N\,t^{60}.
 \end{gathered}
\end{equation}
Put \(\M=\bigcup_{q\le P}\bigcup_{(a,q)=1}\{a/q+\beta:|\beta|\le1/(qQ)\}\) on \(\T\) and \(\mi=\T\setminus\M\). Fractions are reduced, one per residue including \(0/1\), and the arcs are disjoint since \(2P<Q\). We use the exact sharp Mangoldt polynomial \(S(\alpha)=\sum_{1\le n\le N}\Lambda(n)e(n\alpha)\).

\section{Design and external inputs}\label{sec:inputs}
Let \(W(0)=0,\ W(1)=1+\kappa,\ W(2)=1-\kappa\) on residues modulo \(3\), where \(\kappa=1/5\) for \(N\equiv2\pmod3\) and \(-1/5\) otherwise. Define
\[
 S_W(\alpha)=\sum_{n\le N}\Lambda(n)W(n)e(n\alpha),\qquad
 (u,v)=\frac1\ell\left(\sum_{\substack{\nu\le\ell\\2\mid\nu}}e(2^\nu\alpha),
                      \sum_{\substack{\nu\le\ell\\2\nmid\nu}}e(2^\nu\alpha)\right).
\]
All digit sums start at \(1\). The following rows give the monomials and integer coefficients of \(10^6\psi(u,v)\), in corresponding order.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Monomials & Coefficients \\ \midrule
\(v^4,uv^3,u^2v^2,u^3v,u^4\)& \(1\,000\,000,\ 2\,116\,124,\ 4\,398\,740,\ 3\,833\,420,\ 700\,995\)\\
\(u^3,u^2v,uv^2,v^3\)& \(-152\,351,\ -415\,470,\ -442\,320,\ -144\,383\)\\
\(u^2,uv,v^2\)& \(-27\,197,\ -30\,407,\ -6\,171\)\\
\(u\bar u,u\bar v,v\bar v\)& \(-3\,142,\ -5\,017,\ -2\,060\)\\ \bottomrule
\end{tabular}
\end{center}
Swap \(u,v\) throughout for \(N\equiv1\pmod3\), and call the resulting polynomial \(\psi_N=\sum_m\gamma_m m\). Put \(A=389/2500,\ B=5703/40000\),
\[
 \mathcal P(u,v)=A(|u|^2+|v|^2)+2B\Re(u\bar v),\qquad
 T_N=\Re\int_{\T}S_W(\alpha)^2\psi_N(u,v)e(-N\alpha)\dd\alpha .
\]
The full Mangoldt count \(R_\Lambda\) uses all \(1\le n_1,n_2\le N\) with weights \(\Lambda(n_1)\Lambda(n_2)\) and four exponents in \([1,\ell]\). In \(T_N\) each negative monomial subtracts a nonnegative convolution. The five positive quartic coefficients are at most \(1,4,6,4,1\), the multiplicities of the ordered parity patterns, and \(0\le W\le6/5\). Hence
\begin{equation}\label{eq:dom}
 T_N\le(36/25)R_\Lambda/\ell^4,\qquad
 \sum_m|\gamma_m|=13277797/10^6<14 .
\end{equation}
This coefficient argument is independent of the choice of \(\ell\). \cite[\S7.1, Lemma 7.1(i)]{D}

\paragraph{The four certificate inputs.}
We use the following statements in the published numbering of Droll's preprint and the associated versioned data. \cite{D,GF}
Three elementary statements proved there are used where they are cited below: the minimizing Selberg weights, the order-four identity on \([1,2X]\), and the finite Fourier expansion of the hyperbolic cutoff. \cite[Lemmas 5.1, 4.7 and A.1]{D}

\emph{(i) Facets.} Write \(a_0=67/200\). A facet \((\tau_0,\tau_1,b)\) acts on the real and imaginary parts of the two coordinates by its two real two-vectors. Write \(\mathcal R_c\) for the intersection of its inequalities \(h(u,v)\le cb\), where \(h\) denotes the linear part. The four symmetry images of 1,614 base facets give 6,456 entries and 6,452 distinct half-spaces. The list is invariant under conjugation and parity swap, with \(b>0,\ |\tau_i|\le4\). For \(c(y)=(\cos 2\pi y,\sin 2\pi y)\) define
\[
 (\mathcal L_\tau f)(x)=\tfrac12\sum_{2y=x\bmod1}e^{\tau\cdot c(y)} f(y).
\]
For each facet there are positive continuous periodic \(f_1,f_2\) and positive \(\mu_1,\mu_2\) such that \(\mathcal L_{\tau_0} f_2\le\mu_1 f_1,\ \mathcal L_{\tau_1} f_1\le\mu_2 f_2\) and \(\tfrac12\log(\mu_1\mu_2)+a_0\log2\le b\). \cite[Definition 4.1, Lemma 4.2 and Appendix B, item 1]{D}

\emph{(ii) Polynomial.} On \(\mathcal R_{1+10^{-4}}\), either orientation satisfies \(|\psi_N|\le(1-10^{-5})\mathcal P\). \cite[Lemma 7.1(ii), Appendix B]{D}

\emph{(iii) Periodic singular series.} Write \(g(d)=\mu^2(d)\prod_{p\mid d}(p-2)^{-1}\) for odd \(d\), zero for even \(d\), and \(o_d=\ord_d 2,\ o_1=1\). Set
\(\lambda_+(j)=\sum_{r\bmod3}W(r)W(j-r)\) and
\(\lambda_-(j)=\sum_{r\bmod3}W(r)W(r+j)\).
A monomial of degree \(k_m\) contributes a target \(j=N-\sum_{\rm ordinary}2^\nu+\sum_{\rm conjugate}2^\nu\). Its value \(\lambda_m=\lambda_+(j)\) is fixed by its digit parities. For \((d,6)=1\), let \(p_{d,m}(r)\) be the probability of target zero modulo \(d\), with \(N\) replaced by \(r\), drawing its even powers independently from \(\langle4\rangle\) and odd powers from \(2\langle4\rangle\), uniformly. Let \(F_d(r)=\sum_m\gamma_m\lambda_m 2^{-k_m}p_{d,m}(r)\).
Let \(\mathcal J\) be the 16 divisors of \(5005\), \(\mathcal E\) the 594 other squarefree \(d\le2001\) prime to \(6\), and \(\mathcal D=\mathcal J\cup\mathcal E\). Write \(c=0\) for \(3\mid N\), \(c=2\) otherwise, and \(\bar K(o)=3/2\) for odd \(o\), \(2\) for even \(o\). The input is
\begin{align}
 \min_{r\bmod5005}\sum_{d\in\mathcal J}g(d)F_d(r\bmod d)
       +\sum_{d\in\mathcal E}g(d)\min_{r\bmod d}F_d(r)&\ge C_c,\notag\\
 \sum_{d\in\mathcal D}\bar K(o_d)g(d)/o_d&\ge H_*,\notag\\
 \sum_{\gamma_m<0}|\gamma_m|\lambda_m2^{-k_m}=U_c,\qquad
 \sum_m|\gamma_m|\lambda_m&\le20, \label{eq:cert}
\end{align}
where \(H_*=964728963181/500000000000\) and
\[
\begin{array}{c|cc}
 c&C_c&U_c\\ \hline
 0&241300793487/250000000000&2671851/12500000\\
 2&121262154483/125000000000&693987/3125000 .
\end{array}
\]
These are the finite inequalities in the proof of Proposition 7.2, equation (7) and its accompanying bounds. \cite[\S7.2 and Appendix B]{D}

\emph{(iv) Order sums.} With positive odd \(d\) in the first sum, put
\begin{equation}\label{eq:order}
 \sigma=\sum_d g(d)/o_d<1.952,\qquad
 \sigo=\sum_{\substack{(d,6)=1\\o_d\ {\rm odd}}}\frac{g(d)}{2o_d}\ge .54.
\end{equation}
Since \(g(3d)=g(d)\) and \(o_{3d}=\lcm(2,o_d)\) when \((d,6)=1\), the paired sums satisfy
\[
 \sigma=\sum_{(d,6)=1}\frac{\bar K(o_d)g(d)}{o_d}
       =2\sum_{(d,6)=1}\frac{g(d)}{\lcm(2,o_d)}+\sigo .
\]
\cite[Lemma 6.2(ii)--(iii)]{D}

\paragraph{Explicit analytic inputs.}
Use the following statements of the two Karalis--Cleveland preprints. For a primitive character of conductor \(q\ge3\), or for \(\zeta\) with \(q=1\), let \(\delta_\chi\) indicate the latter, \(z=(1-2\pi i B)/N\) for real \(B\), and \(\delta=\pi/2-|\arg z|\). With \(\rho=\tfrac12+i\gamma\), their order-one zero formula gives
\begin{align}
 \sum_n\Lambda(n)\chi(n)(n/N)e^{-nz}
 &=\frac{\delta_\chi}{Nz^2}-\frac1N\sum_\rho\Gamma(1+\rho)z^{-1-\rho}+E,\notag\\
 |E|&\le\sin\delta+
 \frac{|z|^{1/2}\sin\delta}{\sqrt{2\pi}}
 \int_{\mathbb R}(d_\chi+\log(|s|+3))e^{-|s|\delta}\dd s ,
 \label{eq:kc}
\end{align}
where \(d_\chi=\log q+4.16\) for \(q\ge3\), \(6.4\) for \(\zeta\). The change from an induced character modulo \(q'\) to its primitive character for this weight costs at most \(1.8106\log q'\). The principal Gauss sum is \(\mu(q')\). \cite[Lemma 5.3, (5.2)--(5.4), and Lemma 5.26, (5.27) and proof]{KC}

For parity \(\epsilon\) of a primitive nonprincipal character and \(s=3/2+ib\), the one-kernel case is
\begin{equation}\label{eq:poisson}
 \sum_\gamma\frac1{1+(\gamma-b)^2}
 =\tfrac12\log(q/\pi)+\tfrac12\Re\psi_0((s+\epsilon)/2)
       -\Re\sum_n\Lambda(n)\chi(n)n^{-s},
\end{equation}
where \(\psi_0=\Gamma'/\Gamma\). \cite[Lemma 5.10(a)]{KC}\cite[Lemma 2]{KC1} These lemmas are stated for \(q\ge3\). For \(\zeta\) the same proof applied to the Hadamard product of \(\xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)\) adds \(\Re(1/s+1/(s-1))\) to the right-hand side of \eqref{eq:poisson} taken with \(q=1,\epsilon=0\).

For the contour shift we use good heights in \([k,k+1]\) with \(|L'/L(\sigma\pm iT_k)|\ll\log^2(q(k+2))\) on \(-1/2\le\sigma\le2\), the bound \(|b(\chi)|\le2\log q+1.13\) for the finite part of \(L'/L\) at zero when \(\chi\) is primitive and nonprincipal, the identity \(\zeta'(0)/\zeta(0)=\log(2\pi)\), and \(|(L'/L)(-1/2+iy)|\le d_\chi+\log(|y|+3)\). These are the conductor-and-height estimates in Steps 2--5 of the proof of Lemma 1, which impose no relation between \(q\) and \(N\). The unspecified horizontal-edge constant occurs only in a limit at fixed \(q,N\). Finally the twin-prime product \(\Ctw=\prod_{p>2}(1-(p-1)^{-2})\) is in \([.6601618158,.6601618159]\). \cite[Lemma 1, proof, Steps 2--5]{KC1}\cite[\S5.2 and \S16.2, main-term paragraph]{KC}

\section{An explicit sharp progression variance}\label{sec:var}
At the scale \eqref{eq:scales}, put
\(\Psi(y,\chi)=\sum_{n\le y}\Lambda(n)\chi(n)\), and let \(\delta_\chi\) also indicate the principal character of any modulus. If \(q\) is the conductor, put \(J(y)=\log(256q(2+|y|))\).

\paragraph{One-dimensional estimates.}
In \eqref{eq:poisson} the Dirichlet series is bounded in modulus by \(\sum_{n\ge2}(\log n)n^{-3/2}<10\) by integral comparison. For \(3/4\le\Re z\le5/4\) we have \(\Re\psi_0(z)\le3+\log(4+|z|)\). Indeed in the series \(-\gamma_E+\sum_{n\ge0}(1/(n+1)-1/(n+z))\), truncate at \(\lceil1+|z|\rceil\) and bound the remaining absolute sum by \((1+|z|)\sum_{n\ge\lceil1+|z|\rceil}1/[n(n+1)]\). The two extra terms for \(\zeta\) cost at most \(3\). Each zero with \(|\gamma-b|\le1\) contributes at least \(1/2\). Thus
\begin{equation}\label{eq:zeros}
 \#\{|\gamma-b|\le1\}\le40\log(8q(2+|b|)).
\end{equation}

For a character of modulus \(q'\le4X^2\) use \(Y_0=100X\) and \(H(s)=(\sinh(s/Y_0)/(s/Y_0))^2\). On \(-1/2\le\Re s\le2\), \(|H|\le2\min(1,Y_0^2/|\Im s|^2)\), \(H'(0)=0\), and \(0\le H(1)-1\le Y_0^{-2}\), by the exponential integral for \(\sinh z/z\) and its Taylor series. Average the sharp endpoint \(y\) at \(y\exp((U_1+U_2)/Y_0)\), with independent uniform \(U_i\in[-1,1]\). For \(1\le y\le6X\) the interval crossed has length at most \(6X(4/Y_0)e^{2/Y_0}<1\), so the cost is at most \(\log(7X)\). Mellin inversion after averaging is absolutely convergent on \(\Re s=2\), with integrand \(-(L'/L)(s)y^s H(s)/s\). Shift to \(-1/2\) at the good heights of \S\ref{sec:inputs}. At \(1\) the principal residue is \(yH(1)\). The zero residues are \(-H(\rho)y^\rho/\rho\). At \(0\) the residue is \(-b(\chi)\) for odd primitive characters, \(-b(\chi)-\log y\) for even nonprincipal primitive ones, and \(-\log(2\pi)\) for \(\zeta\). The horizontal integrals tend to zero by the quadratic decay of \(H\). The zero sum converges absolutely by \eqref{eq:zeros}.

With \(D=\log(q(Y_0+3))+7\le12t\), the two-sided integral on the left line in absolute value is at most
\(2[5D+2D\log Y_0+1]y^{-1/2}<10^3t^2y^{-1/2}\).
Split at heights \(1,Y_0\), using \(1/|s|\le2\), then \(1/|\Im s|\), then the quadratic decay and \(\log((|v|+3)/(Y_0+3))\le\log(|v|/Y_0)\). Here \(\log Y_0\le4t\). The primitive replacement for the sharp sum costs at most \((\log q'/\log2)\log(7X)\le7t^2\), by summing powers of primes dividing \(q'\). This proves
\begin{equation}\label{eq:perron}
 \Psi(y,\chi)-\delta_\chi y=-\sum_\rho H(\rho)y^\rho/\rho+r(y),
 \qquad |r(y)|\le10^4t^2\quad(1\le y\le6X).
\end{equation}

For \(U\ge1\), either the range \(|\gamma|\le U\) or the shell \(U\le|\gamma|<2U\) contains at most \(200 U J(2U)\) zeros by \eqref{eq:zeros}. For finitely supported coefficients at ordinates counted with multiplicity,
\[
 \int_M^{4M}\Big|\sum_\gamma c_\gamma y^{i\gamma}\Big|^2\frac{\dd y}{y}
 \le10^4\sum_\gamma |c_\gamma|^2J(\gamma).
\]
In \(v=\log(y/M)\) majorize the interval by \(\mathrm e\exp(-v^2/4)\). Its transform contributes \(2\mathrm e\sqrt\pi\,e^{-(\gamma-\gamma')^2}\). In the shell \(j\le|\gamma-\gamma'|<j+1\) the count is at most \(80[J(\gamma)+\log(j+2)]\). Use \(\sum_{j\ge0}(j+2)e^{-j^2}<4\), \(2\mathrm e\sqrt{\pi}<10\) and \(2|c_\gamma c_{\gamma'}|\le|c_\gamma|^2+|c_{\gamma'}|^2\). The same inequality follows for the convergent sums below.

For integers \(1\le h\le M\le2X\), put \(Y=M/h\). The split of the zeros at such a height and the Gram estimate for the low zeros follow the proof of \cite[Proposition 3.3]{D}, where the split is at \(X/h\). In the increment of \eqref{eq:perron} between \(y\) and \(y+h\), the zeros with \(|\gamma|\le Y\) give integrals of \(H(\rho)(y+v)^{-1/2+i\gamma}\) over \(0\le v\le h\). Cauchy's inequality in \(v\), followed by the Gram bound on \([M,4M]\), bounds their squared integral over \(M\le y\le2M\) by \(10^4h^2\,800YJ(2Y)^2\). For each of the two high-zero endpoints use
\[
 \sum_{|\gamma|>Y}\frac{|H(\rho)|^2J(\gamma)}{|\rho|^2}
 \le \frac{800}{Y}\sum_{j\ge0}2^{-j}(J(2Y)+j\log2)^2
 \le 10^4J(2Y)^2/Y.
\]
The Gram bound costs at most \(16\cdot10^8 M^2J(2Y)^2/Y\) per endpoint, including the factor \(y^2\le16M^2\) in logarithmic measure. Combining these three terms and the difference of remainders with \(|\sum_{i=1}^4z_i|^2\le4\sum|z_i|^2\), and using \(J(2Y)\le8t\), gives
\begin{equation}\label{eq:moving}
 \int_M^{2M}|\Psi(y+h,\chi)-\Psi(y,\chi)-\delta_\chi h|^2\dd y
 \le10^{14}Mht^4.
\end{equation}
We also require a bound at a single endpoint. In \(\sum|H(\rho)/\rho|\), the ordinates up to 1 cost \(800J(2)\), each dyadic shell starting below \(Y_0\) costs \(400J(4Y_0)\), and the tail starting at \(Y_0\) costs at most \(400\sum_{j\ge0}4^{-j}(J(2Y_0)+j\log2)\). Since \(J(4Y_0)\le12t\) and \(1+\log_2Y_0\le6t\), \eqref{eq:perron} yields
\begin{equation}\label{eq:pnt}
 |\Psi(y,\chi)-\delta_\chi y|\le10^6\sqrt y\,t^2\quad(1\le y\le6X).
\end{equation}
At \(y=0\) the centered sum vanishes.

\begin{lemma}\label{lem:var}
Put \(u_d(n)=d\,\ind_{(n,d)=1}/\varphi(d)\), \(E_d=S-\sum_{n\le N}u_d(n)e(n\alpha)\), and \(\mathcal B_H(x)=\sum_{j=0}^{H-1}e(jx)\). For integers \(d,H\ge1,\ dH\le X\),
\begin{equation}\label{eq:var}
 \int_\T |E_d(\alpha)\mathcal B_H(-d\alpha)|^2\dd\alpha
 \le C_{\rm sv}XHt^4,\qquad C_{\rm sv}=10^{18}.
\end{equation}
For a measurable set \(G\subseteq\T\), a measurable function \(F:G\to\mathbb C\) satisfying \(|F|\le2|E_d|\) on \(G\), and an integer \(Z\ge1\) with \(dZ\le X\), we have
\begin{equation}\label{eq:level}
 \int_G |F(\alpha)|^2|\mathcal B_Z(d\alpha)|\dd\alpha
 \le1024 C_{\rm sv} X V^5 .
\end{equation}
\end{lemma}
\begin{proof}
Use the clipping argument of \cite[Proposition 3.4]{D}. Write \(h=dH\), \(W_s=(\max(0,s-h),s]\cap(0,2X]\) for integers \(0\le s<2X+h\). Sum squared centered character errors on these windows. For full windows starting at or above \(h\), sum \eqref{eq:moving} on the intervals \([2^jh,2^{j+1}h)\), whose left endpoints sum to at most \(4X\). The increment is constant between successive integers. At most \(3h\) windows remain, including both clipped ends. Each costs at most \(8\cdot10^{12}Xt^4\) by \eqref{eq:pnt}. The sum per character is \(\le10^{16}Xht^4\).

Character orthogonality, averaging over all characters modulo \(d\), gives the same bound summed over \(s\) and unit classes \(r\), centered at \(|W_s|/\varphi(d)\). Replacing this reference by the exact sum of \(u_d(n)\) in the class costs at most \(d/\varphi(d)\le2(1+\log d)\), by factoring off \(\prod_{p\mid d}(1-p^{-2})^{-1}\le\zeta(2)<2\) and using \(\sum_{b\mid d}\mu^2(b)/b\le1+\log d\). For nonunit classes the total mass per \(s\) is \(\le(\log d/\log2)t\le2t^2\). With \(2X+h\le3X,\ d\le h\), the sum of the squared errors over all \(s,r\) is \(\le10^{18}Xht^4\).
By Parseval the left of \eqref{eq:var} sums squared progression errors over starts \(m\), with zeros outside \([1,2X]\). Each progression meeting this interval occurs in \(d\) different pairs \((s,m\bmod d)\) obtained by setting \(s=m+(H-1)d+u,\ 0\le u<d\). The first and last members before clipping are \(m,m+(H-1)d\). Each pair determines \(u\equiv s-m\bmod d\) and then \(m\). Division by \(d\) proves \eqref{eq:var}.

Finally majorize \(|\mathcal B_Z(x)|\) by \(\sum_{0\le k\le\log_2 Z}2^{k+1}\ind_{\|x\|\le2^{-k}}\), using the geometric sum. On the \(k\)-th set the midpoint rotation gives \(|\mathcal B_{H_k}(x)|\ge H_k/2\) for \(H_k=\max(1,\lfloor2^{k-2}\rfloor)\). Since \(H_k\ge2^k/4\) and \(dH_k\le X\), \eqref{eq:var} costs at most \(128 C_{\rm sv}Xt^4\) per level, with at most \(2V\) levels. This gives \eqref{eq:level}.
\end{proof}

\section{Sharp major arcs with the modulus-three weights}\label{sec:arcs}
Put \(D_N(\beta)=\sum_{n=1}^N e(n\beta)\). At a reduced fraction \(a/q\) define
\[
 B(a/q)=\frac1{\varphi(k)}\sum_{r\bmod k}^* W(r)e(ar/q),
 \quad k=\lcm(q,3),\qquad J_W(a/q+\beta)=B(a/q)D_N(\beta).
\]
A star restricts to units. Write \(G(y)=\sum_{d\le y}\mu^2(d)/\varphi(d)\). Grouping \(1/n\) by its radical gives \(G(y)\ge\log y\). Conversely \(n/\varphi(n)=\sum_{d\mid n}\mu^2(d)/\varphi(d)\), and \(\prod_p(1+1/[p(p-1)])\le\mathrm e\) gives \(G(y)\le3(1+\log y)\), for \(y\ge1\).

\paragraph{From the explicit formula to a sharp cutoff.}
For the weight \(v(x)=xe^{-x}\), every character modulo \(q\), and all \(B\in\mathbb R\), we claim
\begin{equation}\label{eq:smooth}
 \left|\sum_n\Lambda(n)\chi(n)v(n/N)e(nB/N)
 -\delta_\chi N(1-2\pi iB)^{-2}\right|
 \le10^5\sqrt N(1+|B|)^{1/2}\log(256q(2+|B|)).
\end{equation}
Set \(d=\min(1,\delta)\) in \eqref{eq:kc}, so \(d^{-1}\le1+2\pi|B|\). The identity
\(|\Gamma(1/2+iy)|^2=\pi/\cosh(\pi y)\) and the recurrence give
\(|\Gamma(3/2+iy)|\le\sqrt{2\pi}(1+|y|)e^{-\pi |y|/2}\). Group ordinates in unit intervals of each sign and use \eqref{eq:zeros}. The zero contribution is at most
\[
 80\sqrt{2\pi N}\,d^{3/2}
 \sum_{k\ge0}(k+2)e^{-dk}\log(8q(k+3)).
\]
Here \(|z|^{-1/2}\sin\delta=\sqrt N(\sin\delta)^{3/2}\).
Use \(\log(8q(k+3))\le\log(32q/d)+dk\). The sums of \(1,k,k^2\) against \(e^{-dk}\) are at most \(2/d,4/d^2,16/d^3\). The displayed sum without its prefactor is bounded by \(32d^{-2}\log(32q/d)\). For the remainder of \eqref{eq:kc}, Jensen's inequality on the exponential density gives
\(1+2N^{-1/2}d^{-1/2}(d_\chi+\log(3+1/d))\).
Adding the primitive replacement from \S\ref{sec:inputs} proves \eqref{eq:smooth}.

Put \(\Delta=t^{-8}\). Convolve \(\ind_{[3\Delta/2,1-\Delta/2]}\) with four probability boxes centered at zero of width \(\Delta/4\), obtaining \(h\). It is supported on \([\Delta,1]\) and equals one on \([2\Delta,1-\Delta]\). Put \(k(x)=h(x)e^x/x\) there and zero elsewhere. For the Fourier transform with kernel \(e(-ux)\),
\(|\widehat k(u)|\le10^6t^{32}(1+|u|)^{-3}\). In fact \(\|h^{(j)}\|_1\le(8/\Delta)^j\) for \(j\le3\) by differences of boxes, and \(|(e^x/x)^{(i)}|\le3\mathrm e\, i!\Delta^{-i-1}\) for \(i\le3\). Use the \(L^1\) bound for \(|u|\le1\) and integrate by parts three times otherwise.
Fourier inversion against \eqref{eq:smooth} replaces the pole by exactly \(I_h(\beta)=N\int h(s)e(N\beta s)\dd s\), since \(N(1-2\pi i B)^{-2}\) is the transform of the continuous weight. When \(|B|=|N\beta|\le N,\ q\le\sqrt N\), use \(1+|B+u|\le(1+|B|)(1+|u|)\) and bound the logarithm by \(3t+\log(2+|u|)\). Its integral against \((1+|u|)^{-5/2}\) is at most \(10t\). Thus for \(F_{h,\chi}=\sum\Lambda(n)\chi(n)h(n/N)e(n\beta)\) the remainder has size
\[
 |F_{h,\chi}-\delta_\chi I_h|\le \tfrac12 t^{40}\sqrt{N(1+N|\beta|)}.
\]
The prefactor before absorption is \(10^{12}t^{33}\).

\paragraph{Orthogonality after translation.}
First take an unweighted additive sum at a reduced \(b/d+\beta\).
On units modulo \(d\), expand \(e(nb/d)\) in characters. The principal pole is \(\mu(d)I_h/\varphi(d)\). If \(R_\chi\) denotes the preceding remainder (with character conjugated as necessary), its error over reduced numerators has square norm
\[
 \sum_{b\bmod d}^*
 \left|\frac1{\varphi(d)}\sum_\chi\overline{\chi(b)}\tau(\chi)R_\chi\right|^2
 =\frac1{\varphi(d)}\sum_\chi|\tau(\chi)|^2|R_\chi|^2
 \le d\max_\chi|R_\chi|^2 .
\]
Indeed \(\sum_{\chi\bmod d}|\tau(\chi)|^2=\varphi(d)^2\) by Parseval on the unit group. Prime powers supported on \(p\mid d\) must be restored to the additive sum. For each \(b\) they contribute at most \(t\log d/\log2\), since each prime contributes total weight at most \(t\). Their vector norm is at most \(\sqrt d\,t\log d/\log2\), which fits the other half of \(\sqrt d\,t^{40}\sqrt{N(1+N|\beta|)}\). This also works at \(d=1\), where that correction vanishes.

For \(W(n)=\sum_{j=0}^2\widehat W_j e(jn/3)\) each coefficient has absolute value at most \(2/3\), so their absolute sum is \(<4\). Fix \(j,q,\beta\). As \(a\) runs over the units, the rational parts \(a/q+j/3\) are distinct on \(\T\). For \(j=0\) the denominator is \(q\). For \(j=1,2\), if \(3\nmid q\) it is \(3q\). If \(q=3q_1\) with \(3\nmid q_1\), the numerator at denominator \(q\) is \(a+jq_1\). Cancellation gives \(q/3\) exactly when \(3\mid a+jq_1\), and otherwise \(q\). If \(9\mid q\), that numerator is a unit at \(3\) and the denominator stays \(q\). No prime away from \(3\) cancels. Thus each group at denominator \(d\) is a subset of the full reduced numerators at \(d\), including \(0/1\) when it occurs. Sum its squared error using the preceding estimate, then sum the \emph{distinct} denominators, at most \(5q\) in total and each at most \(3P<\sqrt N\). The weighted sum of the principal coefficients is \(B(a/q)\) because averages over units at \(\lcm(q,3)\) project uniformly to units at \(d\).

By the triangle inequality for the numerator vectors the squared error for \(W\) is at most \(80q\, t^{80}N(1+N|\beta|)\). Integrate over \(|\beta|\le1/(qQ)\) and sum \(q\le P\). The resulting squared norm is at most \(320Nt^{-39}\), since
\[
 t^{80}\{2P/Q+N(1+\log P)/Q^2\}\le4t^{-39}.
\]
This keeps the integration width of the original arc even when the translated denominator drops by three.

\paragraph{Unit averages and completion.}
By the Chinese remainder theorem the nonzero coefficients are at \(b/d+s/3\) with \((d,3)=1,\ d\) squarefree, \((b,d)=1,\ s=0,1,2\). They equal \(\mu(d)B_s/\varphi(d)\), where
\[
 B_0=1,\quad B_1=(-1+i\sqrt3\,\kappa)/2,\quad B_2=\overline{B_1}.
\]
Indeed the unit average at \(d\) is a Ramanujan sum. When \(9\mid q\), summing over lifts in the \(3\)-part vanishes. Consequently \(\sum_{q\le P,a}^*|B(a/q)|^2\le2G(P)\). Returning from \(h\) to the sharp sum by circle Parseval costs at most \(4\sqrt N/t^3\) in norm (at most \(3\Delta N+3\) end-strip integers, weight at most \(6t/5\)). For \(I_1=N\int_0^1 e(N\beta s)\dd s\), real-line Plancherel gives \(\int_{\mathbb R}|I_h-I_1|^2\le3N\Delta\). The geometric formula gives \(|I_1-D_N|\le2\) on \(|\beta|\le1/2\), by \(|e^{iy}-1-iy e^{iy}|\le y^2/2,\ |e^{iy}-1|\ge2|y|/\pi\) for \(|y|\le\pi\). Multiplying the last two norm costs by \(\sqrt{2G(P)}\), and using \(\|D_N\|_{2,\T}=\sqrt N\), yields
\begin{equation}\label{eq:sharp}
 \|S_W-J_W\|_{2,\M}\le100\sqrt N/t^3,\qquad
 \|J_W\|_{2,\M}\le\sqrt{2NG(P)} .
\end{equation}

Use \(S_W^2\) for a sum and \(|S_W|^2\) for a difference. For nonzero even \(j\) put
\(f(j)=\prod_{p>3,\,p\mid j}(p-1)/(p-2)\).
For all sum targets \(|j-N|\le4\cdot2^\ell\) and all nonzero differences \(|j|\le 2^\ell\), the major-arc Fourier coefficient in units \(N\) differs from \(2\Ctw\lambda_\pm(j)f(j)\) by less than \(10^{-7}\).
Indeed the local sum over \(s\) of \(B_s^2e(-js/3)\) is \(3\lambda_+(j)/4\), and for \(|B_s|^2\) it is \(3\lambda_-(j)/4\), by orthogonality at three. Away from three the Euler factors are \(1+c_p(j)/(p-1)^2\), with \(c_p\) the Ramanujan sum. Since \(j\) is even their product is \((8/3)\Ctw f(j)\).

Here are the four errors, each divided by \(N\). Substitution in either product costs \((100/t^3)(2\sqrt{6V}+100/t^3)\) by \eqref{eq:sharp}. Extending the local \(\beta\) integrals to a full period costs \((Q/N)\sum q|B(a/q)|^2\le20Vt^{-20}\), using \(|D_N|\le1/(2\|\beta\|)\). To complete the series, each \(s\)-component includes all \(d\le P/3\). Since \(|c_d(j)|\le(d,j)\) for squarefree \(d\) and \(d/\varphi(d)\le6d^{1/8}\) (separate primes \(<17\)), its absolute tail above \(R\) is bounded by
\[
 36\sum_{d>R}(d,j)d^{-7/4}\le108\,\tau(|j|)R^{-3/4}.
\]
Expand \((d,j)=\sum_{l\mid d,j}\varphi(l)\) and use
\(\sum_{m>u}m^{-7/4}\le3\max(1,u)^{-3/4}\). The inequality \(\tau(n)\le40^6 n^{1/4}\) follows by separating the six primes below 17, using \((1-2^{-1/4})^{-2}<40\), and \(2\le p^{1/4}\) thereafter. With \(R=P/3,\ |j|\le2N\), the cost including all \(s\) is \(\le10^{13}e^{-t/8}t^{60}\).
Finally the full archimedean coefficient is \(N-|j|\) for a difference and \(N-|j-(N+1)|\) for a sum. Its discrepancy from \(N\) is \(\le4\cdot2^\ell+1\). The product estimate \eqref{eq:product} below gives \(2\Ctw\lambda_\pm f(j)\le30\log t\). Thus the total satisfies
\begin{equation}\label{eq:arcerror}
 \frac{100}{t^3}\big(2\sqrt{6V}+100/t^3\big)+20Vt^{-20}
 +10^{13}e^{-t/8}t^{60}+30\log t\,(4e^{-\sqrt{t\log2}}+e^{-t})<10^{-7}.
\end{equation}
At zero difference retain \(d\le P/3\) prime to three and all \(s\). Their squared mass is \(\tfrac32(1+\kappa^2)\sum_{d\le P/3,(d,3)=1}\mu^2(d)/\varphi(d)\). Inserting the prime 3 in \(G\) increases the restricted sum by at most \(3/2\). Using the first two errors of \eqref{eq:arcerror} gives
\begin{equation}\label{eq:majorzero}
 N^{-1}\int_{\M}|S_W|^2\dd\alpha\ge(1+\kappa^2)\log(P/3)-10^{-7}.
\end{equation}

\section{The finite digit average and the class sieve}\label{sec:arith}
\paragraph{An order truncation.}
For any positive integer \(D\) with \(\log D\le2Y^2,\ Y\ge100\),
\begin{equation}\label{eq:product}
 \Ctw\prod_{\substack{p\mid D\\p>2}}\left(1+\frac1{p-2}\right)\le3\log Y.
\end{equation}
For primes up to \(Y^3\) include all odd primes and multiply their twin factors. The product is bounded by \(\tfrac12\prod_{p\le Y^3}p/(p-1)\). There are at most \(2Y^2/\log(Y^3)\) remaining prime divisors, each adding at most \(1/(Y^3-2)\) to the log. Rosser and Schoenfeld's Theorem 8, (3.29), for \(x\ge286\), bounds the product through \(x\) by \(e^{\gamma_E}\log x(1+1/(2\log^2 x))\), with \(\gamma_E\) Euler's constant. At \(x=Y^3\) the resulting bound divided by \(\log Y\) is \(<3\) at \(Y=100\) and decreases. \cite{RS}

The integer \(D=\prod_{1\le j\le Y}(2^j-1)\) has logarithm at most \(Y^2\). It contains every odd squarefree modulus of order at most \(Y\) as a divisor. Hence \(\Ctw\sum_{o_d\le Y}g(d)\le3\log Y\), and partial summation gives \(\Ctw\sum_{o_d>Y}g(d)/o_d\le3(\log Y+1)/Y\).

\begin{lemma}\label{lem:period}
For a monomial of degree \(k\) in either design, let \(j(\boldsymbol\nu)\) denote its signed target. On the product of the \(k\) uniform probability spaces \([1,\ell]\cap\mathbb Z\), let \(I\) be the product of the indicators imposing its required digit parities. Then
\begin{equation}\label{eq:period}
 \left|\mathbb E[If(j)]-
 \sum_{(d,6)=1}g(d)\,2^{-k}p_{d,m}(N\bmod d)\right|
 \le\frac{(6k+6)\log\ell+3}{\Ctw\ell}.
\end{equation}
\end{lemma}
\begin{proof}
For all choices \(0<N-4\cdot2^\ell\le j\le N+4\cdot2^\ell<2N\), and \(f(j)=\sum_{d\mid j,(d,6)=1}g(d)\). Fix one \(d\) with \(o=o_d\le\ell\), and put \(h=\lcm(2,o)\). The empirical distribution \(\mu\) of a digit modulo \(h\) determines both parity and its power modulo \(d\). If \(r=\ell\bmod h\), its distance in \(\ell^1\) from the uniform law \(\pi\) is
\(2r(h-r)/(h\ell)\le h/(2\ell)\le o/\ell\). This also holds for \(h>\ell\).

In the \(i\)-th term of the product-measure telescoping identity, the other digit laws are \(\pi\) in slots before \(i\), \(\mu\) after \(i\), and slot \(i\) carries \(\mu-\pi\). Choose any second slot \(l\ne i\), possible since \(k\ge2\). Fix the digit in slot \(i\) and every digit except slot \(l\). For the target to vanish, \(2^{\nu_l}\) must hit one fixed residue modulo \(d\), for either sign. If attainable, this is a single class modulo \(o\). Its probability under \(\pi\) is \(1/o\) and under \(\mu\) at most \(1/o+1/\ell\). Imposing any of the parity indicators can only decrease that absolute bound. Integrating over slot \(l\) first therefore bounds the integrand seen by \(\mu-\pi\) by \(2/o\). The cost per replaced coordinate is at most \(2/\ell\). Under the final product of uniform laws the prescribed parities occur with probability \(2^{-k}\). Conditional on them, the digits modulo \(d\) have the two uniform subgroup or coset laws defining \(p_{d,m}\). Summing the \(k\) replacements against \(g(d)\) costs at most \(6k\log\ell/(\Ctw\ell)\).

For \(o_d>\ell\), fix the other \(k-1\) digits and form \(D=\prod_{\nu=1}^{\ell}|j(\nu)|\). All factors are nonzero and \(\log D\le\ell\log(2N)\le2\ell^2\). Each such modulus divides at most one target as the free exponent varies. The total finite tail, even after dropping the parities, is at most \(\ell^{-1}\sum_{d\mid D}g(d)\le3\log\ell/(\Ctw\ell)\). The uniform tail likewise costs at most \(\sum_{o_d>\ell}g(d)/o_d\), by ignoring the parity indicator of a free digit. Adding the three bounds proves \eqref{eq:period}.
\end{proof}

On \(\mathcal D\), \eqref{eq:cert} gives a lower bound for the complete signed mean simultaneously in \(N\). On its complement drop the positive monomials. For each negative monomial the conditional hit probability with the required parities is at most \(1/\ord_d4=\gcd(2,o_d)/o_d\le\bar K(o_d)/o_d\) after fixing the other digits. Using \eqref{eq:order} gives the complete signed mean at least
\(H_c=C_c-U_c(\sigma-H_*)\), Droll's floor \(\mathrm{mainFloor}_4\), by the argument in the proof of \cite[Proposition 7.2]{D}. In particular the genuine major-arc signed integral \(T_{N,\M}\), with the same integrand as \(T_N\), satisfies
\begin{equation}\label{eq:majorfloor}
 T_{N,\M}/N\ge 2\Ctw H_c-p(t),\qquad
 p(t)=40\,\frac{30\log(2V)+3}{\ell}+14\cdot10^{-7}.
\end{equation}
Here the periodic error is multiplied by \(2\Ctw\sum|\gamma_m|\lambda_m\), and the coefficient error by \(\sum|\gamma_m|\). The parity restriction was imposed before both sums.

\begin{lemma}\label{lem:sieve}
Under the hypotheses and at the even \(N\) of Theorem~\ref{th:main}, for every positive even \(h<N\) and \(r=1,2\),
\begin{equation}\label{eq:sieve}
 \sum_{\substack{n\le N-h\\n\equiv r\bmod3}}\Lambda(n)\Lambda(n+h)
 \le4.006\,N\,2\Ctw f(h).
\end{equation}
\end{lemma}
\begin{proof}
Let \(A(z)=\sum_{d\le z}g(d)\) and \(H_m(z)=\sum_{d\le z,(d,m)=1}g(d)\). In \(g=b*(n\mapsto1/n)\) the nonconstant local coefficients are \(b(2)=-1/2,\ b(p)=2/[p(p-2)],\ b(p^2)=-1/[p(p-2)]\) for odd \(p\). Thus \(\sum b(d)=1/(2\Ctw)\). From \(\sum_{n\ge3}1/[n(n-2)]=3/4\) we get \(\sum|b|\le1.5 e^{9/4}<15\). The logarithmic moment costs at most \(15[(\log2)/2+4\sum_{n\ge3}\log n/[n(n-2)]]<165\), using \(n/(n-2)\le3\) and \(\int_2^\infty(\log x)x^{-2}\dd x=(1+\log2)/2\). Compare the harmonic sum up to \(z/d\) with \(\log(z/d)\) to error at most 1 for \(d\le z\), charging \(\log z\) to \(\log d\) for \(d>z\). This gives
\[
 |A(z)-\log z/(2\Ctw)|\le200,\qquad A(z)\le 2f(h)H_{3h}(z).
\]
The latter follows by removing all prime factors of \(3h\) before summing \(g\).

Take \(z=\lfloor N^{1/4}/t^3\rfloor\). Droll's finite minimizing Selberg weights on the odd squarefree \(d\le z\) prime to \(3h\) have \(\xi_1=1,\ |\xi_d|\le1\) and
\(\sum_{d,e}\xi_d\xi_e/\varphi([d,e])=1/H_{3h}(z)\). \cite[Lemma 5.1(i)--(ii) and the proof of Proposition 5.2]{D}
For a prime \(n+h>z\), \((\sum_{d\mid n+h}\xi_d)^2=1\). Bound its log by \(t\) and sum the nonnegative square against \(\Lambda(n)\) in class \(r\). Each \([d,e]=M\) imposes one unit class modulo \(3M\), given by \(n\equiv-h\bmod M,\ n\equiv r\bmod3\). Orthogonality and \eqref{eq:pnt} give \((N-h)/(2\varphi(M))\) with error at most \(10^6\sqrt N\,t^2\), since \(3M\le3z^2\le4X^2\). There are at most \(z^2\) ordered weight pairs. The omitted small primes and proper powers among \(n+h\) number at most \(z+\sqrt N\,t/\log2\). The resulting upper bound is
\[
 Nt f(h)/A(z)+10^6 N/t^3+(z+\sqrt N\,t/\log2)t^2 .
\]
Use \(\log z\ge t/4-3\log t-1\). In units \(2\Ctw f(h)N\) the first term is at most \(t/(t/4-3\log t-1-400\cdot.660162)<4.005\). The remaining terms together are \(<10^{-6}N\) before normalization. Since \(2\Ctw f(h)>1\), this proves \eqref{eq:sieve}.
\end{proof}

\section{The exceptional set on the minor arcs}\label{sec:rows}
Write \(\mathcal V=\{\alpha:(u(\alpha),v(\alpha))\notin\mathcal R_{1+10^{-4}}\}\). Our objective here is
\begin{equation}\label{eq:rare}
 (14/N)\int_{\mi\cap\mathcal V}|S_W|^2\dd\alpha<10^{-6}.
\end{equation}
We use Droll's cyclic windows, factorization rectangles and Fej\'er rows. The constants that depend on divisor multiplicity will be bounded in mean square at two different points in the argument. \cite[Propositions 4.3, 4.4 and 4.8, Lemmas 4.6 and 4.7]{D}

\subsection{Distortion and the lifted frequencies}
Fix one facet. For \(n\) successive digits of either starting parity let \(I_n\) be the integral of the exponential of the unnormalized sum of its linear forms on the orbit \(y,2y,\ldots,2^{n-1}y\). The two positive functions in the facet certificate, bounded above and away from zero on \(\T\), give \(I_n\le K_h\exp(n(b-a_0\log2))\) for some fixed \(K_h\). This follows by integrating the weighted inverse-branch operators successively, starting from a constant multiple of the corresponding positive function. Jensen's inequality gives \(I_n\ge1\), so \(b\ge a_0\log2\).

For even \(n\), let \(\mathcal L^{(n)}\) be the resulting alternating \(n\)-step operator. Match preimages of \(x,x'\in[0,1)\) with the same binary prefix. In the \(j\)-th orbit position their distance is at most \(2^{j-n}\). Using the weaker slope bound \(6\), the two exponents differ by at most \(12\pi\sum_{j<n}2^{j-n}<12\pi\). It follows that
\(\inf\mathcal L^{(n)}1\ge e^{-12\pi}\int\mathcal L^{(n)}1=e^{-12\pi}I_n\).
Since the parity resets, positivity gives \(I_{kn}\ge(e^{-12\pi}I_n)^k\). Taking \(k\)-th roots in the certified upper rate eliminates \(K_h\). An extra digit multiplies the integral by at most \(e^6\), and \eqref{eq:haar} allows \(e^7\). For independent segments of total length \(m\), either starting parity and either segment possibly empty, exponential Markov at height \(mb\), followed by a union over facets, now gives
\begin{equation}\label{eq:haar}
 {\mathbb P}(\text{segment mean outside }\mathcal R_1)
 \le C_F2^{-a_0m},\qquad C_F=10^{44}>6456\,e^{2(12\pi+7)} .
\end{equation}
In particular \(|\mathcal V|\le X^{-.335+.00005}\) by
\(\ell\log2\ge t-\sqrt{t\log2}-2\log2\). The measure bound is invariant under translation.

Fix a translate \(x=\alpha+j_0/3\), \(j_0\in\{0,1,2\}\). Its exceptional set consists of \(x\) for which \(\alpha\in\mathcal V\cap\mi\). For an integer \(X^{.1665}\le Z\le256X^{.333}\), put \(m=\lfloor\log_2 Z^3\rfloor\), so \(28\,000\,000<m\le\ell\). Indeed \(.001w>\sqrt{(w+1)\log2}+25\log2\), and \(Z^3\ge X^{.4995}\). For \(0\le s<\ell\) the cyclic window of length \(m\) beginning at \(s+1\) has a segment of length \(j=\min(m,\ell-s)\) beginning there, and a wrapped segment of length \(i=m-j\) beginning at 1. Regard its two phases as independent variables \((y_1,y_2)\), with the digit parities starting at 1 and \(s+1\), respectively. Write the two partial sums in the even and odd coordinates and divide each by \(m\). At \((y_1,y_2)=(2\alpha,2^{s+1}\alpha)\) the mean over the \(\ell\) windows equals \((u,v)\) because each digit occurs \(m\) times. If \((u,v)\) violates a dilated facet then some window violates the same facet.

Let \(B_s\subset\T^2\) be the set where the window violates an undilated facet. For the nonnegative Fej\'er kernel \(K_D(y)=\sum_{|r|<D}(1-|r|/D)e(ry)\) put
\[
 \Psi_s=(\pi^2/4)^2\,\ind_{B_s}*(K_{2^i}\otimes K_{2^j}).
\]
In the central rectangle \(|h_1|\le2^{-i-1},\,|h_2|\le2^{-j-1}\) the change in each mean coordinate is at most \(2\pi/m\), by summing the geometric progression of phase displacements. For each facet \(24\cdot2\pi/m<10^{-4}a_0\log2\le10^{-4}b\). Hence around any violation of a dilated facet the whole rectangle lies in \(B_s\). The sine formula gives \(K_D(h)\ge4D/\pi^2\) on \(|h|\le1/(2D)\), proving \(\Psi_s\ge1\) there at the original center. Also \(0\le\Psi_s\le7\) and \(\int\Psi_s\le7C_F2^{-a_0m}\) by \eqref{eq:haar}.

Lifting the \(\Psi_s\) at the two indicated phases with \(\alpha=x-j_0/3\), and summing them, gives a trigonometric polynomial \(P_Z(x)=\sum_D\rho_Z(D)e(Dx)\), nonnegative everywhere and \(\ge1\) throughout the exceptional set. The \(s\)-th lift sends
\((k_1,k_2)\mapsto D=2k_1+2^{s+1}k_2\), multiplying coefficients by unit phases. Since \(|k_1|<2^i,\ |k_2|<2^j,\ i\le s,\ s+j\le\ell\), only \((0,0)\) lifts to zero and \(|D|\le4\cdot2^\ell\le X\). In particular
\begin{equation}\label{eq:rhozero}
 Z\rho_Z(0)\le C_W\ell Z^{-(3a_0-1)},\qquad C_W=10^{48},
\end{equation}
since \(2^m>Z^3/2\).

For the nonzero frequencies we need a divisor factor. In one window let \(U=2^{\max(i,j)},\,U'=2^{\min(i,j)}\), so \(UU'=2^m\) and \(U\ge X^{.24975}/\sqrt2>X^{.24}\). For \(D\ne0\), removing its 2-part from \(\tau(|D|)^2\) costs at most \((1+\log_2 X)^2\). In its odd part the primes \(>X^{.01}\), counted with multiplicity, contribute at most \(2^{200}\). Multiply the remaining prime factors in succession, ending each group as soon as its product reaches \(X^{.23}\). Each group is \(\le X^{.24}\). At most four reach \(X^{.23}\), with at most one unfinished group. Thus, by submultiplicativity, the remaining squared divisor count is bounded by the largest \(\tau(b)^{10}\) among these group products (allow \(b=1\)). Sum instead over all positive odd divisors \(b\le X^{.24}\) of \(D\). For each fixed shorter index, the coefficient of the longer index in \(D\) is a power of two, invertible modulo \(b\). Hence at most \(2U/b+1\le3U/b\) longer indices qualify for each of at most \(2U'\) shorter indices, including zero-length segments.

Let \(d_k(n)\) count ordered \(k\)-factorizations. For each prime power, sort its atoms by color in each of several colorings and zip their sorted lists. The multiplicities of the resulting color tuples recover all original marginals. Thus \(d_b d_c\le d_{bc}\) pointwise, and the same holds for any number of factors. Since \(\sum_{n\le y}d_k(n)/n\le(1+\log y)^k\), the preceding count gives
\begin{align}
 \sum_{k_1,k_2:\,D\ne0}\tau(|D|)^2
 &\le6\cdot2^{200}(1+\log_2X)^2\,2^m V^{1024},\notag\\
 \frac1Z\sum_{D\ne0}|\rho_Z(D)|\tau(|D|)
 &\le10^{60}V^{515}Z^{-(3a_0-1)/2}.
 \label{eq:rhodiv}
\end{align}
Apply Cauchy before the lift for the second line. The squared norm of the two-variable coefficients is at most \(49C_F2^{-a_0m}\) by Parseval and the bounds on \(\Psi_s\). Sum the absolute bounds over \(\ell\) windows, including all collisions. The power of \(Z\) after division is \(-1+3(1-a_0)/2=-.0025\), since \(2^m\le Z^3\). For the prefactor use \(7\sqrt6\,2^{100}\sqrt{C_F}<10^{54}\) and \(\ell(1+\log_2 X)\le4V^2\).

\subsection{Two truncations in the exact prime polynomial}
For \(x=\alpha+j_0/3\) as above, Dirichlet approximation with \(\lfloor3Q\rfloor+1\) points gives \((b,q)=1,\ q\le3Q,\ |qx-b|\le1/(\lfloor3Q\rfloor+1)<1/(3Q)\). A denominator \(q\le P/3\) would put \(\alpha\) in a major arc, because subtracting \(j_0/3\) gives denominator at most \(3q\). Thus
\begin{equation}\label{eq:shell}
 X^{.49}\le P/3<q\le3Q\le X^{.51},\qquad |x-b/q|\le q^{-2}.
\end{equation}
Let \(G\) consist of the translated exceptional minor points with \(|S(x)|>X^{.65}\). On its complement within the exceptional minor set, the mass divided by \(X\) is \(\le X^{-.03495}\) by \eqref{eq:haar}. For every \(d\le X\), expand \(u_d(n)=(d/\varphi(d))\sum_{l\mid(n,d)}\mu(l)\). For \(l<q/2\) use \(\|lx\|\ge1/(2q)\), and otherwise the progression length is at most \(4X/q\). Hence its Fourier polynomial is bounded by \(2(1+\log d)\tau(d)\max(q,4X/q)<X^{.62}\). To see \(\tau(d)\le16^{1024}d^{.1}\), for \(p\le1024\) use \((k+1)p^{-.1k}\le(1-2^{-.1})^{-1}<16\), and \(2\le p^{.1}\) otherwise. Thus \(|S|\le2|E_d|\) on \(G\), simultaneously for every such \(d\), as in the proof of \cite[Lemma 4.6(ii)]{D}.

For \(z=\lfloor(2X)^{1/4}\rfloor\), the fourth convolution power of \(\delta_1-\mu_{\le z}*\mathbf1\) is supported above \(2X\). Convolving its binomial expansion with \(\Lambda\) gives, up to \(2X\),
\[
 \Lambda=\sum_{h=1}^4(-1)^{h-1}\binom4h
    \mu_{\le z}^{*h}*\mathbf1^{*(h-1)}*\log .
\]
This is the order-four Heath-Brown identity used by Droll. \cite{HB}\cite[Lemma 4.7]{D}
Divide every ordered factor slot into dyadic intervals \([D,2D)\), keeping each M\"obius cutoff and the product bound \(\le2X\). There are at most \(4(2V)^8\) boxes, each with at most eight slots. In the following partition use the first eligible slot in any tie.

\emph{Short boxes.} If the product of the lower endpoints is at most \(X^{.6670}\), assign the whole box to \(R\). Its absolute contribution is at most \(6\cdot2^8 V X^{.6670}\).

\emph{One long smooth slot.} In any remaining box with a smooth slot (\(\mathbf1\) or \(\log\)) of lower endpoint \(D\ge X^{.3329}\), choose one and call the product of the other slots \(k\). Assign tuples with \(d_8(k)>K_I=V^{520}\) to \(U_{\rm bad}\) and all others to \(R\). For the latter, \(k\le K=\lfloor2X/D\rfloor\), and its multiplicity is at most \(K_I\). With \eqref{eq:shell} we have
\[
 \sum_{k\le K}\min\{D,1/(2\|kx\|)\}
 \le30[(q+K)(1+\log q)+KD/q].
\]
In blocks of \(\lfloor q/2\rfloor\) consecutive indices the points are \(1/(2q)\)-separated. The first block also avoids zero by that distance. Ordering distances on each side gives a harmonic sum bounded by \(4q(1+\log q)\) per block, apart from at most two terms of size \(D\) on each later block. There are at most \(3K/q\) later blocks, as in \cite[Lemma 4.6(iii)]{D}. The smooth-slot geometric sum, also when clipped at \(2X/k\), costs at most twice its displayed summand, and partial summation for a log costs at most \(3V\). With \(q+K\le3X^{.6671}\) and \(KD/q\le2X^{.51}\), summation over both kinds of boxes gives on \(G\)
\begin{equation}\label{eq:pointR}
 |R(x)|\le10^{10}V^{532}X^{.6671}.
\end{equation}

\emph{Remaining boxes.} Choose one slot of lower endpoint \(\ge X^{.1665}\) if present, otherwise choose the two largest. A single lower endpoint is \(<X^{.333}\), including M\"obius slots. In the second case the product of the two chosen endpoints exceeds \(X^{.6670(2/8)}>X^{.1665}\) and is \(<X^{.333}\). The complementary product of lower endpoints exceeds \(X^{.6670-.333}>2\). Call the short product \(n\) and the complementary product \(k\). Subdivide their two product ranges into dyadic rectangles \(Z\le n<2Z,\ M\le k<2M\). A group of \(r\) slots spans at most \(r\) such intervals, so there are at most 64 rectangles per box. Empty rectangles with \(MZ>2X\) are omitted. We have \(X^{.1665}\le Z\le256X^{.333},\ M\ge2\). Assign each tuple with \(\tau(n)>K_S=V^{135}\) to \(U_{\rm bad}\), subject still to \(kn\le2X\).

Both assignments to \(U_{\rm bad}\) have now been made in the original factor variables. Each ordered tuple in each convolution summand has one box, one chosen grouping, and one destination. Thus at a product \(v\le2X\) the absolute sum of omitted weights is at most \(15t d_8(v)\), since the four binomial coefficients sum to 15. If it is nonzero, then \(d_8(v)>K_I\) or \(\tau(v)>K_S\), by divisibility of the omitted cofactor or short product. There is no multiplicity from Fourier modes. Circle Parseval, \(d_8^3\le d_{512}\), \(d_8^2\tau\le d_{128}\), and \(\sum_{v\le2X}d_b(v)\le2XV^{b-1}\) give
\begin{equation}\label{eq:omitted}
 X^{-1}\int_{\T}|U_{\rm bad}|^2\le450(V^{513}/K_I+V^{129}/K_S)\le900V^{-6}.
\end{equation}
The sum on the right majorizes the indicator of the union, so overlapping divisibility conditions cause no undercount.

For the retained part alone expand \(\ind_{kn\le2X}\) on \(n\bmod(2Z+1)\) by the finite Fourier transform of its interval in \([Z,2Z)\). Its coefficients \(c_k(h)\) satisfy \(|c_k(h)|\le w_h=2/(1+\min(h,2Z+1-h))\), \(0\le h\le2Z\), and \(\sum_h w_h\le12V\), by the geometric sum. Absorb \(c_k(h)/w_h\) on the long side and \(e(hn/(2Z+1))\) on the short side. This gives the exact identity on the whole circle
\begin{align}
 S=R+U_{\rm bad}+\sum_i\sum_h w_{i,h}T_{i,h},\qquad
 T_{i,h}(x)=\sum_{M_i\le k<2M_i}a_k\sum_{Z_i\le n<2Z_i}b_ne(knx),\notag\\
 \#\{i\}\le10^5V^8,\qquad \max_n|b_n|\le6VK_S,\qquad
 \sum_k|a_k|^2\le100M_i V^{65}. \label{eq:rect}
\end{align}
The short side has at most two factors and hence at most \(\tau(n)\) factorizations. On the long side \(|a_k|\le6t d_8(k)\) and \(\sum_{k<2M_i}d_{64}(k)\le2M_iV^{63}\) since \(M_iZ_i\le2X,\ Z_i\ge2\). Coefficients depend on \(i,h\). This finite decoupling is Droll's Lemma A.1. \cite{D}

\subsection{High rows and the common low-row set}
Fix the translate. For \emph{each} rectangle take the preceding majorant \(P_{Z_i}\) for this translate, constructed with \(m_i=\lfloor\log_2 Z_i^3\rfloor\). Write \(M,Z,\rho\) for that rectangle's parameters. Its nonnegative symmetric kernel and row are
\[
 \begin{gathered}
 \mathcal K_i(x,y)=\sum_{Z\le n,n'<2Z}K_{2M}(nx-n'y),\\
 L_i(x)=\int_\T\mathcal K_i(x,y)P_Z(y)\dd y,\qquad
 W_i=Z^2\rho(0)+Z^{1-.0010}.
 \end{gathered}
\]
In the expansion in \(y\) a nonconstant mode \(D\) of \(P_Z\) must satisfy \(D=r n'\), where \(0<|r|<2M\). Summing over \(n\) gives a geometric sum at \(rx\), up to a unit phase. Thus
\[
 |L_i(x)-Z^2\rho(0)|
 \le\sum_{D\ne0}|\rho(D)|\sum_{\substack{n'\mid |D|\\Z\le n'<2Z}}
      |\mathcal B_Z((|D|/n')x)|.
\]
Every \(d=|D|/n'\) satisfies \(dZ\le |D|\le X\). Apply \eqref{eq:level} on \(G\) to the \emph{actual sharp} \(F=S\). The integral of the row deviation against \(|S|^2\) is at most \(1024 C_{\rm sv}XV^5\sum_{D\ne0}|\rho(D)|\tau(|D|)\). Let \(G_i=\{x\in G:L_i(x)>W_i\}\). Markov's inequality with excess \(Z^{1-.0010}\), followed by \eqref{eq:rhodiv} and the rectangle count, gives
\begin{equation}\label{eq:high}
 X^{-1}\int_{\bigcup_i G_i}|S|^2
 \le10^{87}V^{528}X^{-.1665(.0025-.0010)} .
\end{equation}
All modes of a rectangle use its one row, so this union costs the number of rectangles only.

Set \(E=G\setminus\bigcup_iG_i\). For each \(i\), everywhere on the circle \(\ind_E\le P_{Z_i}\), and \(L_i\le W_i\) on \(E\). For one mode \(T=T_{i,h}\) let \(I=\int_E|T|^2\), \(c_n(x)=\overline{T(x)}b_n e(Mnx)\). Integrating \(\bar T T\) and applying Cauchy in \(k\) gives
\[
 I^2\le\sum_k|a_k|^2
       \sum_{k=M}^{2M-1}\left|\int_E\sum_n c_n(x)e((k-M)nx)\dd x\right|^2 .
\]
Majorize the last interval by four times the Fej\'er weights at \(k-M\), extending the sum before expansion. The double integral then has kernel \(K_{2M}(nx-n'y)\). By positivity,
\(|c_n(x)c_{n'}(y)|\le\max |b_n|^2(|T(x)|^2+|T(y)|^2)/2\). Symmetry and \(\ind_E\le P_Z\) bound either inner row integral by \(W_i\). Dividing by \(I\) if positive yields \(I\le4\sum|a_k|^2\,\max|b_n|^2 W_i\). Moreover \eqref{eq:rhozero} and \(MZ\le2X\) imply \(4MW_i\le8(C_W\ell+1)X^{1-.1665(.0010)}\). The triangle inequality in \(L^2(E)\), first over modes and then rectangles, now yields
\begin{equation}\label{eq:low}
 X^{-1}\int_E\left|\sum_{i,h}w_{i,h}T_{i,h}\right|^2
 \le10^{67}V^{356}X^{-.1665(.0010)} .
\end{equation}
The factors are \(100V^{65}\), \(36V^2K_S^2\), \(8(C_W\ell+1)\), \((12V)^2\), and \((10^5V^8)^2\).

At \(w=40\,000\,000\) the logarithms of the bounds in \eqref{eq:high} and \eqref{eq:low} are \(<-547,-274\). On \(G\), \eqref{eq:pointR} squared times \(|\mathcal V|/X\) has logarithm at most \(20\log10+1064\log(w+2)-.000750w<-100\). These bounds decrease for larger \(w\). Sum the low-\(|S|\) bound and \eqref{eq:high}. On \(E\) use three times the sum of \eqref{eq:omitted}, \eqref{eq:low} and the squared remainder bound. This controls the mass of \(S(x)\) on each translated set. Returning to the same original \(\mi\cap\mathcal V\) for all three translates, the weighted triangle inequality in \(L^2\) costs at most \(16\) in squared mass. Explicitly,
\[
 \frac{14}{N}\int_{\mi\cap\mathcal V}|S_W|^2
 \le112\big[X^{-.03495}+e^{-547}
             +3(900V^{-6}+e^{-274}+e^{-100})\big]<10^{-6}.
\]
This proves \eqref{eq:rare}.

\section{Pair energies and the count}\label{sec:assembly}
For \(h=2^{\nu_1}-2^{\nu_2}\ne0\), the full Fourier coefficient of \(|S_W|^2\) is bounded above by \(4.006N\,2\Ctw\lambda_-(h)f(h)\) by applying \eqref{eq:sieve} in each unit class, exchanging the two integers when \(h<0\). Subtracting the major coefficient of \S\ref{sec:arcs} bounds the minor coefficient divided by \(N\) by
\(3.006\cdot2\Ctw\lambda_-(h)f(h)+10^{-7}\).
At zero the full mass is \(\le(1+\kappa^2)Nt+10^7\sqrt N\,t^3\), by \(\Lambda^2\le t\Lambda\) and \eqref{eq:pnt} in the two unit classes modulo 3. By \eqref{eq:majorzero} its minor part divided by \(N\ell\) is bounded by
\begin{equation}\label{eq:diag}
 (1+\kappa^2)\log2\,d(t)+(10^7e^{-t/2}t^3+10^{-7})/\ell,\qquad
 d(t)=\frac{t/2+80\log t+\log3}{\ell\log2}.
\end{equation}

The integral of \(\mathcal P|S_W|^2\) over \(\mi\) is a linear combination with weights \(A,B\) of the equal-parity and opposite-parity energies. The equal-parity energy has a diagonal at frequency zero with coefficient \(1/\ell\). All ordered off-diagonal pairs enter with nonnegative coefficients. If the parities agree, \(\lambda_-(h)=2(1+\kappa^2)\). If they differ, \(\lambda_-(h)=1-\kappa^2\). In \(f(h)=\sum_{d\mid h,(d,6)=1}g(d)\), divisibility is equivalent to \(o_d\mid\nu_1-\nu_2\). Among \(\nu_1>\nu_2\) there are at most \(\ell^2/(2\lcm(2,o_d))\) equal-parity pairs, by summing the decreasing function \((\ell-x)_+\) over positive multiples of \(\lcm(2,o_d)\). For opposite parities \(o_d\) must be odd, and the number is at most \(\ell^2/(4o_d)\), since \(4o_d\sum_{j=0}^{J-1}(\ell-(2j+1)o_d)=\ell^2-(\ell-2Jo_d)^2\). Double for both orientations. These are the pair counts in the proof of \cite[Proposition 6.3]{D}. The coefficient per unit of the off-diagonal sieve multiplier in the combined normalized energy is therefore bounded by
\begin{align}
 D_*&=2\Ctw\{A(1+\kappa^2)(\sigma-\sigo)+B(1-\kappa^2)\sigo\}\notag\\
 &=2\Ctw\{(15171/93750)\sigma-(9357/375000)\sigo\}<.400.
 \label{eq:slope}
\end{align}
In particular the increase in passing from 3 to 3.006 costs \(<.00240\). The total additional off-diagonal coefficient error is at most \((A+B)10^{-7}\).

For comparison, Droll's reference margin in class \(c\) is
\begin{equation}\label{eq:margin}
 m_c=2\Ctw H_c-3D_*-A(1+\kappa^2)(.5001)\log2 .
\end{equation}
Equations \eqref{eq:cert} and \eqref{eq:order} give \(m_0>.014025,\ m_2>.020238\). Indeed after subtracting \(3D_*\), the factor multiplying \(2\Ctw\) is
\(C_c-U_c(\sigma-H_*)-(15171/31250)\sigma+(9357/125000)\sigo\), decreasing in \(\sigma\) and increasing in \(\sigo\). Use \(2\Ctw>2(.6601)\) on its positive lower bound and \(\log2<.694\) in the diagonal. These are the margins of \cite[Lemma 7.3, proof]{D}.

Inside the dilated polytope \(|\psi_N|\le\mathcal P\). The quadratic form is nonnegative everywhere since \(A>B>0\). We may therefore integrate \(\mathcal P|S_W|^2\) on the whole of \(\mi\) for an upper bound on the inside cost. Outside, use \(|\psi_N|\le14\) and \eqref{eq:rare}. Combining with \eqref{eq:majorfloor} gives
\begin{align}
 T_N/N &\ge m_c-.00240-p(t)-e(t),\notag\\
 e(t)&=10^{-6}+(A+B)10^{-7}
 +A(10^7 e^{-t/2}t^3+10^{-7})/\ell \notag\\
 &\hspace{12mm}+A(1+\kappa^2)\log2\,\max(0,d(t)-.5001).
 \label{eq:budget}
\end{align}
The following estimates are obtained by substituting
\(\ell\ge(t-\sqrt{t\log2}-2\log2)/\log2\). At \(w\ge40\,000\,000\),
\(p(t)<.000383,\ d(t)<.500101,\ e(t)<.000003\).
After dividing numerator and denominator by \(t\), the upper bounds for the numerators use \(\log(2+2t)/t,\ \log t/t,\ 1/t\), all decreasing here, and the lower denominator increases. The other endpoint comparisons use \(V\le w+2\) and the decrease of \((\log C+k\log(w+2))/w\) for the positive constants and exponents used in \S\ref{sec:rows}. The square-root loss in \eqref{eq:haar} decreases after division by \(w\). In \eqref{eq:arcerror} the exponential terms decrease because \(60/t<1/8\) and \(2<\sqrt{t\log2}\log t\). In \eqref{eq:sieve} both \((3\log t+1+400\cdot.660162)/t\) and the normalized remainder decrease. These comparisons extend the endpoint estimates to the full ray. The signed floors from \eqref{eq:budget} are \(T_N/N>.011239\) in class 0 and \(>.017452\) in class 2.

It remains to impose the prime and exponent ranges of \eqref{eq:count}. At each ordered digit tuple discard summands that are primes \(\le N^{3/4}\) or proper prime powers. Choosing their position and value determines the other summand. Each pair has weight at most \(t^2\), so the cost per tuple is bounded by \(2(N^{3/4}+\sqrt N\,t/\log2)t^2<10^{-5}N\). Also \((\ell/L)^4\ge(1-1/L)^4>.9999\). By \eqref{eq:dom},
\begin{equation}\label{eq:last}
 \frac{r_4(N)}{2NL^4}\ge
 \frac12\left(\frac{\ell}{L}\right)^4
 \left(\frac{25}{36}\frac{T_N}{N}-10^{-5}\right).
\end{equation}
The resulting lower bounds exceed \(.0038970\) and \(.0060541\), respectively. This proves Theorem~\ref{th:main}.

\begin{remark}
Under the hypotheses of Theorem~\ref{th:main}, for every even \(N\ge2\exp(100\,000\,000)\) the same estimates give \(p(t)<.00017,\ d(t)<.5001,\ e(t)<.000002\). Equations \eqref{eq:budget} and \eqref{eq:last} give \(r_4(N)/(2NL^4)>.0039\) throughout this range. For \(3\nmid N\) the lower bound exceeds \(.0061\).
\end{remark}

The ancillary files contain the scalar enclosures for \eqref{eq:budget} and \eqref{eq:last}, the periodic minima, the order sums and the facet slope bounds. The Collatz--Wielandt certificates and polynomial domination on the polytope are Droll's inputs from the cited versioned data.

\end{document}